\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Cubics and quartics with the same prime denominators over all number fields},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Cubics and quartics with the same prime denominators over all number fields}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct one recursive set of rational primes for which
solubility of smooth cubics and quartics in three or four unknowns is
undecidable over the corresponding localisation of the
integers of every number field.
The set can grow more slowly than any prescribed computable
unbounded nondecreasing bound.
A unit congruence records a program output, and a norm
preserves the negative inputs by testing power classes of
increasing order.
We determine exactly the possible extension degrees of a
solution, including when the fields must be totally real.
Every coded input has a rational point and local integral
points, and none has an ordinary integral point.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}
A diophantine equation over a localisation of \(\Z\) may
acquire solutions after extending the ground field.
To use the same prime denominators over different fields
one needs to control the negative inputs. We do this with
a condition on one unit. The norm of the unit gives a
power congruence over \(\Q\). Increasing the order of
the power test makes the obstruction survive every fixed
finite degree.

The Diophantine representation theorem of Davis, Putnam,
Robinson and Matiyasevich~\cite{DPR,Mat} concerns ordinary
integers. The preprint of Sun and Xie~\cite[Theorem 1.1]{SX}
treats four nonnegative or five arbitrary integers.
Another approach is to allow selected denominators.
Poonen~\cite{Poonen03} used elliptic curves to obtain
undecidability over a large subring of the rationals.
Poonen and Shlapentokh~\cite{PS35} studied large subrings
of number fields. Our question concerns one sparse support that works
simultaneously over all number fields, with few variables
and with prescribed behaviour at local places. We do not
use a theorem on representations with few unrestricted
unknowns.

For \(m\ge1\) use
\[
 \big(p(mZ+5)-1\big)^2=m^2p(p^3-q^3+pU^2)
\]
in four variables and put \(U=0\) for three.
Write \(\Sigma\) for a set of rational primes. Its bounds
in the following theorem are
\(\#\{s\in\Sigma:s\le X\}\le g(\lfloor X\rfloor)\)
and \(\sum_{s\in\Sigma}s^{-\epsilon}<\infty\) for every
\(\epsilon>0\).
\begin{restated}{th:universal141}
For any computably enumerable \(W\subseteq\mathbb N\)
and computable nondecreasing unbounded \(g:\mathbb N\to\mathbb N\)
there exist a recursive set \(\Sigma\) of rational primes,
with the bounds of Theorem~\ref{th:localdegree141}, and
a computable array of primes \(m_{e,j}>37\) outside \(\Sigma\).
For every number field \(K\), every \(j\ge v_2([K:\Q])\)
and every ring
\[
      \Z[\Sigma^{-1}]\subseteq A\subseteq
                        \mathcal O_K[\Sigma^{-1}],
\]
the following are equivalent at \(m=m_{e,j}\):
\begin{enumerate}
\item \(e\in W\).
\item \(p(mZ+5)=1\) is soluble over \(A\).
\item Equation \eqref{eq:allthree141} is soluble over \(A\).
\item Equation \eqref{eq:allfour141} is soluble over \(A\).
\item The \(A\)-points of \eqref{eq:allfour141} are Zariski dense.
\end{enumerate}
Both quartics are smooth, geometrically integral and use
all their variables. Each has a rational point and a point
over every \(\Z_l\), but no point over \(\Z\) at these
inputs. On an affirmative input of either quartic, after
writing \(q=p+Y\), one may take \(p\) equal to the reciprocal
of one prime in \(\Sigma\) and all other coordinates
nonnegative integers.
\end{restated}

For degree \(12\), taking \(j=2\) makes the order in the
power test a multiple of eight. This order cannot divide
the degree. On a positive input the prime \(s\) will be
\(5\bmod m\), giving \(p=q=1/s,\ Z=(s-5)/m,\ U=0\).
Then \(p(mZ+5)=1\), so both sides are zero.

Figure~\ref{fig:norm141} gives the two directions of the
reduction. The equation in a possibly nonnormal ring is
first considered in the upper ring. On a negative input
all norms of units belong to the subgroup of \(k\)-th
powers modulo \(m\), whereas the class of five has order
\(k\). The lower ring already contains every required
positive witness.
\begin{figure}[ht]
\centering
\(\begin{tikzcd}[row sep=13mm,column sep=28mm]
 s\equiv5\bmod m \arrow[r,"p=1/s"]&
 \Z[\Sigma^{-1}]\text{-point}\arrow[d,hook]\\
 5^{[K:\Q]}N(p)\equiv1\bmod m&
 \mathcal O_K[\Sigma^{-1}]\text{-point}\arrow[l,"\text{norm}"']
\end{tikzcd}\)
\caption{A selected prime gives a point in every intermediate
ring. The bottom implication is necessary for any point in
the largest ring.}
\label{fig:norm141}
\end{figure}

A second lift uses the cubic
\(p(5+m(Z(1+Y)+\delta U^2))=1\), omitting \(U\)
at \(\delta=0\). Write \(V_{m,\delta}\) for this model.
The reduction to the unit equation survives in every ring.
\begin{restated}{th:good141}
Take \(\Sigma,m_{e,j},W\) as in Theorem~\ref{th:universal141}.
For either value of \(\delta\) and \(m=m_{e,j}\),
\(V_{m,\delta}\) is smooth over \(\Z\) with geometrically
integral fibres and has a \(\Z_l\)-point for every prime
\(l\). Over \(\Q\) it is rational, all variables are
essential, and it is not isomorphic even geometrically to
a product of a split one-dimensional torus with affine space.

For every number field \(K\), \(j\ge v_2([K:\Q])\) and
\(\Z[\Sigma^{-1}]\subseteq A\subseteq\mathcal O_K[\Sigma^{-1}]\),
\[
      e\in W
       \quad\Longleftrightarrow\quad V_{m,\delta}(A)\ne\varnothing
       \quad\Longleftrightarrow\quad
        V_{m,\delta}(A)\text{ is Zariski dense}.
\]
There are no ordinary integer points on these inputs.
On affirmative inputs \(p\) can be the reciprocal of a
single prime in \(\Sigma\), with all other coordinates
nonnegative integers.
\end{restated}

At \(m=41\), inverting \(251\) gives \(p=1/251,\ Z=6\)
at \(Y=U=0\), since \(251=5+41\cdot6\).

There is an exact converse to the norm obstruction when
the field may vary. Here the conic is \(p(mZ+5)=1\)
and \(s_i^*\) is the auxiliary prime of stage \(i+1\)
in Section~\ref{sec:unitcase141}.
\begin{restated}{th:mindegree141}
Use the support and the Cantor pairing of
Theorem~\ref{th:universal141}. Fix \(e,j\), write
\(i=\langle e,j\rangle,\ m=m_{e,j},\ k=2^{i+1}\).
For each of the conic, the two quartics
\eqref{eq:allthree141}--\eqref{eq:allfour141} and the two
cubics \eqref{eq:good141}, the set of degrees \([K:\Q]\)
of number fields in which the equation has a point over
\(\mathcal O_K[\Sigma^{-1}]\) is
\[
         \begin{cases}
         \mathbb Z_{>0}& e\in W,\\
         k\mathbb Z_{>0}& e\notin W .
         \end{cases}
\]
The same sets result if only totally real fields are
allowed. For an excluded input the degree-\(k\) field
can be chosen totally real, with the solution requiring
no prime denominator besides \(s_i^*\).
\end{restated}

For \(e=j=0\) the negative case forces even degree and
a totally real quadratic field suffices. The proof fits
a monic polynomial to a norm at a prescribed rational point.

For comparison, Section~\ref{sec:linearcase141} begins
with an algorithm over finite sets of places. The effective
hyperelliptic bound of B\'erczes, Evertse and Gy\H{o}ry
\cite{BEG} provides a finite list, and the remaining tests
take place in a finite quotient of a unit group.
The related unscaled family
\((p(mZ+b)-1)^2=p(p^3-q^3)\) has the following exact
answer over \(\Z\).
\begin{restated}{th:seven141}
For \(m\ge1\) and \(b\in\Z\) let \(X_{m,b}\) be the surface
\begin{equation}\notag
           (p(mZ+b)-1)^2=p(p^3-q^3).
\end{equation}
It is a smooth geometrically integral quartic with a rational
point and an integral point over \(\Z_l\) for every prime \(l\).
All members are isomorphic over \(\Q\). The exact number of
ordinary integer solutions is
\begin{equation}\notag
 \sum_{\epsilon=\pm1}\ \sum_{j\in\{-2,0,1,2,4\}}
                 {\bf1}_{b\equiv\epsilon j\bmod m}.
\end{equation}
In particular, when \(m\ge9\), exactly seven of the \(m\)
input classes have solutions.
\end{restated}

For \(m=9,\ b=3\) the answer is zero although the
equation has local integral points at every prime.
Section~\ref{sec:unitcase141} gives a complete unit
test over arbitrary subrings of \(\Q\), including a
truth-table upper bound. Section~\ref{sec:universallocal141}
then changes the equations to remove any requirement on
new elliptic points.

\section[Three variables over rings of integers]{A linear case over rings of \(S\)-integers}
\label{sec:linearcase141}

Suppose the last variable in the quadratic expression occurs
linearly, with coefficient a multiple of \(p\). There is an
effective reduction when setting \(p=0\) leaves a nonzero
constant in the equation. In this case the affine hypersurface
is smooth.

Let \(K\) be a number field, \(S\) a finite set of places
containing the archimedean places, and \(R=\mathcal O_{K,S}\).
Take a separable cubic \(F(T)\in R[T]\) and let
\(F^{[3]}(p,q)=p^3F(q/p)\). Let \(A,c\in R\) be nonzero
and let \(B(p,q)\in R[p,q]\) have degree at most one.
Consider the three-variable equation
\begin{equation}\label{eq:linearcase141}
     \big(p(AZ+B(p,q))-c\big)^2=pF^{[3]}(p,q).
\end{equation}

\begin{theorem}\label{th:linearcase141}
Equation \eqref{eq:linearcase141} defines a smooth geometrically
integral affine quartic. Its \(R\)-points can be described
effectively and without repetitions by a finite labelled disjoint
union of cosets of finite-index subgroups of \(R^\times\),
each with explicit Laurent polynomial coordinate functions.
This description also holds after imposing any finite list
of polynomial congruences modulo nonzero ideals of \(R\).
Existence and finiteness are decidable. Over \(\Z\) the
entire solution set is finite and effectively computable.
\end{theorem}
\begin{proof}
The coordinate \(p\) is a unit in the coordinate ring over
\(K\), since the equation gives \(c^2\) as a multiple of
\(p\). The change
\[
       t=q/p,\qquad v=(p(AZ+B)-c)/p^2
\]
identifies the variety over \(K\) with
\(\mathbb G_m\times\{v^2=F(t)\}\). Its inverse is
\begin{equation}\label{eq:inverse141}
        q=pt,\qquad Z=A^{-1}\big(pv+c/p-B(p,pt)\big).
\end{equation}
The separable cubic gives smoothness and geometric integrality.
The coefficient of \(pq^3\) in the equation is nonzero.

At an \(R\)-point the same divisibility gives \(p\mid c^2\)
in \(R\). Adjoin to \(S\) the prime divisors of \(c\) to form
\(S'\). Then \(t,v\in\mathcal O_{K,S'}\). By the effective
height bound of B\'erczes, Evertse and Gy\H{o}ry
\cite[Theorem 2.2]{BEG} the list of such pairs on the cubic
is finite and computable. Use the bound with exponent two,
degree three and right-hand coefficient one. A height bound
in a fixed number field permits enumeration, for instance
by bounding the coefficients of primitive minimal polynomials.

List the principal ideal divisors of \((c^2)\) in \(R\)
and choose one generator \(p_0\) for each. This is effective
by ideal factorisation and the class and unit group algorithms
for number fields, quotienting the ideal class group by the
classes of the inverted primes. For the generators one can
also enumerate elements after deciding principality.
Write \(p=p_0u\) with \(u\in R^\times\). For fixed \(p_0,t,v\),
\eqref{eq:inverse141} expresses every coordinate as a Laurent
polynomial over \(K\) in \(u\). To impose integrality multiply
by a common nonzero denominator \(M\in R\), then require the
cleared values to vanish modulo \(MR\). A congruence
modulo an ideal \(\mathfrak a\) on a polynomial in the
coordinates works in the same way after clearing its own
denominator \(M'\), using \(M'\mathfrak a\).
The image of \(u\) in a single finite quotient thus decides
all tests. From generators of \(R^\times\) compute its image
there and take the cosets of the kernel that pass. Distinct
ideals, distinct pairs on the cubic and distinct units give
distinct solutions by the forward map. Finally each retained
coset has the cardinality of a finite-index subgroup of
the unit group, whose rank is known. This decides finiteness.
\end{proof}

\subsection{A family with an exact answer at every modulus}

\begin{theorem}\label{th:seven141}
For \(m\ge1\) and \(b\in\Z\) let \(X_{m,b}\) be the surface
\begin{equation}\label{eq:seven141}
           (p(mZ+b)-1)^2=p(p^3-q^3).
\end{equation}
It is a smooth geometrically integral quartic with a rational
point and an integral point over \(\Z_l\) for every prime \(l\).
All members are isomorphic over \(\Q\). The exact number of
ordinary integer solutions is
\begin{equation}\label{eq:sevenn141}
 \sum_{\epsilon=\pm1}\ \sum_{j\in\{-2,0,1,2,4\}}
                 {\bf1}_{b\equiv\epsilon j\bmod m}.
\end{equation}
In particular, when \(m\ge9\), exactly seven of the \(m\)
input classes have solutions.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{th:linearcase141} with \(F=1-T^3\).
The choice \(p=q=1,\ Z=(1-b)/m\) works over \(\Q\)
and integrally at every prime away from \(m\).

We give local points also at the primes dividing \(m\).
When \(b\) is an \(l\)-adic unit take \(p=q=1/b,\ Z=0\).
For odd \(l\mid b\) take \(q=Z=0\) and solve
\(p^2+bp-1=0\) starting at the simple root \(1\bmod l\).
This gives \(pb-1=-p^2\).

At two with \(4\mid b\) take \(Z=0\). If \(8\mid b\)
solve \(p^2+bp-1=0\) at \(p=1\bmod2\). If
\(b\equiv4\bmod8\) solve \(3p^2-bp+1=0\) there instead.
At the starting value \(1\) the polynomial is divisible
by eight and the derivative has valuation one in both
cases. Hensel's inequality therefore applies. Take
\(q=0\) in the first case and \(q=-2p\) in the second,
since then \(pb-1=3p^2\).
For \(b\equiv2\bmod4\) choose \(p=\pm1\) so that
\(pb\equiv6\bmod8\). The integer
\(pb(2-pb)/8\) is odd and hence a cube \(u^3\) in
\(\Z_2\), by lifting its root modulo two.
With \(Z=0,\ q=2pu\) we obtain
\[
                1-(q/p)^3=1-pb(2-pb)=(pb-1)^2 .
\]
This exhausts the local conditions.

Globally \(p\mid1\) forces \(p=\pm1\).
The integral points of \(v^2=1-t^3\) are precisely
\[
           (t,v)=(1,0),\ (0,\pm1),\ (-2,\pm3).
\]
Indeed \(t>1\) is impossible, \(t=-1\) fails directly,
and for \(t\le-2\) the equation
\(|v|^2-(-t)^3=1\) gives \((|v|,-t)=(3,2)\)
by the theorem of Mih\u ailescu~\cite{Cat141}.
For each \(p,t,v\), the unique possible solution has
\(q=pt,\ Z=(p(1+v)-b)/m\).
This is integral precisely for the term indexed by
\(\epsilon=p\) and \(j=1+v\) in \eqref{eq:sevenn141}.
The five pairs have distinct \(v\). Thus the sum counts
solutions without duplication even when congruence classes
coincide for small \(m\).
\end{proof}

\begin{example}
For \(m=9\) the classes \(0,\pm2\) each have two
solutions, \(\pm1,\pm4\) each have one, and \(3,6\)
have none. For \(b=3\) the rational point above has
\(Z=-2/9\). The only missing integral place for this
point is three, where \(p^2+3p-1\) has a simple root
at \(1\bmod3\). Thus the example passes every local test
although there is no global integral point.
\end{example}
\section[One prime denominator]{One prime denominator in a smooth quartic}
\label{sec:unitcase141}

We retain \(X_{m,b}\) and add the four-variable equation
\begin{equation}\label{eq:fourunits141}
       \big(p(mZ+b)+mqU-1\big)^2=p(p^3-q^3).
\end{equation}
The two equations have the same decision problem over
every unital subring of \(\Q\). We first determine that
problem exactly, then construct a recursive localisation
where it has a prescribed degree of undecidability.
The parameter in the reduction will be a computably
chosen prime. No polynomial formula for that prime in
terms of the input is assumed.

\begin{lemma}\label{lem:fivepoints141}
The five pairs in the proof of Theorem~\ref{th:seven141}
are all the affine rational points of \(v^2=1-t^3\).
\end{lemma}
\begin{proof}
Put \(x=1-t\). The equation becomes
\(v^2=x^3-3x^2+3x\). For clarity we use the standard
two-isogeny descent~\cite[Chapter X]{AEC}. For the curve
with coefficients \(a,b\) in \(y^2=x^3+ax^2+bx\),
its partner has coefficients \(-2a,a^2-4b\). The descent
images are the square classes of \(x\), with values \(1,b\)
at infinity and \((0,0)\), respectively, using each
curve's own coefficient \(b\). The product of their
cardinalities is \(4\cdot2^{\mathrm{rank}}\). Here the
first image is \(\{1,3\}\), since \(x\ge0\) and only
three can occur with odd valuation. The partner has
coefficients \(6,-3\), so its image is contained in
\(\{1,-1,3,-3\}\) and contains \(-3\).
Class \(-1\) would give coprime integers \(u,w\) with
\[
                     n^2=-u^4+6u^2w^2+3w^4.
\]
Reduction modulo three gives \(3\mid u,n\), and division
by three then forces \(3\mid w\). This excludes \(-1\)
and hence also \(3\) on the partner. The rank is zero.
At five and eleven the cube map is bijective and the
group orders are six and twelve. Reduction on the
prime-to-characteristic torsion gives order dividing
six, already accounted for by the displayed affine
points and infinity.
\end{proof}

\begin{proposition}\label{prop:ring141}
For \(m>0,\ b\in\Z\) the four-variable variety
\eqref{eq:fourunits141} is smooth and geometrically integral.
All four coordinates are essential, as are all three for
\eqref{eq:seven141}. For any unital subring \(R\subseteq\Q\),
either equation has an \(R\)-point if and only if
\begin{equation}\label{eq:test141}
     bp\equiv1+vp^2\bmod mR
      \quad\text{for some }p\in R^\times,\quad
            v\in\{0,1,-1,3,-3\}.
\end{equation}
Each such pair gives one solution of \eqref{eq:seven141}
and a full affine line of solutions of \eqref{eq:fourunits141}.
\end{proposition}
\begin{proof}
Write \(H=p(mZ+b)+mqU-1\). The pair \(p=q=0\) is
impossible. On the two charts \(p\ne0,\ q\ne0\)
one eliminates \(Z\) or \(U\), respectively, after
adjoining \(H\). The base \(H^2=p(p^3-q^3)\) is smooth off the vertex
and geometrically integral. To see essentiality in four
variables, a constant directional derivative killing the
equation must kill the coefficients of \(Z^2,U^2\).
Thus it fixes \(p,q\), and the remaining derivative
forces both other components to vanish. In three variables
the \(Z^2\) coefficient first fixes \(p\), then the
\(Z\) coefficient fixes \(Z\), and finally \(pq^3\)
fixes \(q\).

At a rational solution in four variables \(p=0\)
would allow \(mqU=1\). Over a subring this extra chart
occurs exactly when \(m\) is a unit, since \(mqU=1\)
already gives an inverse to \(m\). In that case
\eqref{eq:test141} holds trivially. Otherwise \(p\ne0\)
in both models. Set \(t=q/p\) and divide the expression
inside the square by \(p^2\) to obtain \(v\).
Lemma~\ref{lem:fivepoints141} gives integral \(t,v\),
with \(t\) determined by \(v\). Thus
\[
            1=p(mZ+b+mtU-pv)
\]
where \(U=0\) for the surface. This proves that \(p\)
is a unit and gives \eqref{eq:test141}. Conversely
take \(q=pt\) and
\[
        Z=\frac{p^{-1}+pv-b}{m}-tU .
\]
The congruence is exactly what makes this expression
integral over \(R\). Here \(U\) can range freely in
the four-variable problem. This accounts for every
solution with \(p\ne0\).
\end{proof}

\begin{theorem}\label{th:localdegree141}
Let \(W\subseteq\mathbb N\) be any computably enumerable
set and let \(g\) be a computable nondecreasing unbounded
function from \(\mathbb N\) to itself. There are a recursive
set \(\Sigma\) of primes and a computable increasing sequence
of primes \(l_i>37\) outside \(\Sigma\), with
\[
    \#\{s\in\Sigma:s\le X\}\le g(\lfloor X\rfloor),\qquad
    \sum_{s\in\Sigma}s^{-\epsilon}<\infty\quad(\epsilon>0).
\]
Put \(R=\Z[\Sigma^{-1}]\). Each of the following problems,
with arbitrary input \(m\ge1,\ b\in\Z\), is truth-table
equivalent to \(W\):
\[
  p(mZ+b)=1,\qquad X_{m,b}(R)\ne\varnothing,\qquad
  \text{\eqref{eq:fourunits141} has an \(R\)-point}.
\]
The first equation is also over \(R\). In all three problems
one can use the same many-one reduction \(i\mapsto(l_i,5)\).
Both quartics on these inputs have rational points and points
over every \(\Z_l\), and have no ordinary integral points.

In the quartics use the unimodular replacement \(q=p+Y\).
On each affirmative coded input only \(p\) needs a denominator.
It can be chosen as the reciprocal of a single prime of
\(\Sigma\), with all other coordinates nonnegative integers.
On negative inputs even the full ring \(R\) gives no solution.
\end{theorem}
\begin{proof}
Enumerate \(W\) in stages \(n=1,2,\ldots\), allowing at most
one new index \(i<n\) at stage \(n\). This may be achieved
by delaying outputs without losing any. At the beginning
of stage \(n\) choose the next prime \(l_{n-1}\) larger
than all previously chosen primes and than \(37,n\).
We impose a stronger condition than needed over \(\Q\).
Put \(k=2^n\). Require
\[
  l_{n-1}\equiv1\bmod 12,\qquad l_{n-1}\equiv1\bmod 2k,
  \qquad s\in(\F_{l_{n-1}}^\times)^k
                \quad(s\text{ already in }\Sigma)
\]
and require \(l_{n-1}\) to be a quadratic nonresidue
modulo each of \(5,7,13,29,37\). To prove existence, let
\(M_0\) be the compositum of the cyclotomic field of
conductor \(12\cdot 2k\) and the splitting fields of
\(T^k-s\) for earlier \(s\). This Galois extension is
unramified at those five primes, by the discriminants
and the exclusion of primes at most \(37\) from \(\Sigma\).
It is linearly disjoint from the compositum of the five
quadratic fields generated by square roots of those primes.
Indeed any nontrivial intersection would contain a quadratic
subfield of the latter compositum, ramified at one of them.
By Chebotarev~\cite{LO126} we can split in \(M_0\) and
be inert in all five quadratic fields, which gives the
required residues by reciprocity. Searching primes with
the displayed elementary tests therefore terminates.
For \(l=l_{n-1}\), quadratic reciprocity gives
\[
      \left(\frac5l\right)=
      \left(\frac{21}l\right)=
      \left(\frac{29}l\right)=
      \left(\frac{13}l\right)=
      \left(\frac{37}l\right)=-1 .
\]
Every previously inverted prime is a square modulo \(l\),
and \(-1\) is a square there.

At every stage first add an auxiliary prime \(s^*_{n-1}\)
larger than all primes chosen so far, than \(2^{n^2}\),
than \(5^k\) and than an integer \(T\) with \(g(T)\ge2n\).
Impose
\[
  s^*_{n-1}\equiv5^k\bmod l_{n-1}^{k},\qquad
  s^*_{n-1}\equiv1\bmod l_j\ (j<n-1),\qquad
  s^*_{n-1}\equiv1\bmod a\ (1\le a\le n).
\]
Here \(l_{n-1}>n\), so the Chinese remainder theorem
and Dirichlet's theorem apply. This prime is a \(k\)-th
power modulo the new input prime. It will be used to
realise an exact extension degree.

If \(i\) is newly printed at this stage, choose one new
prime \(s\) larger than all primes chosen so far, than
\(2^{n^2}\) and than an integer \(T\) with \(g(T)\ge2n\).
Impose
\begin{align*}
 s&\equiv5\bmod l_i^n,\\
 s&\equiv1\bmod l_j\quad (j<n,\ j\ne i),\\
 s&\equiv1\bmod a\quad(1\le a\le n,\ \gcd(a,l_i)=1).
\end{align*}
The conditions are compatible since all moduli in the
last two lines are prime to \(l_i\). Find \(s\) by Dirichlet's
theorem on primes in progressions and put it into \(\Sigma\). There are
at most two additions at each stage. At the first addition
of stage \(n\) the bound \(g\) already allows \(2n\)
primes, and the series is dominated by
\(2\sum_{n\ge1}2^{-\epsilon n^2}\). To decide membership up to any given
bound, run until the next possible lower bound \(2^{n^2}\)
exceeds it. This also works when \(W\) is finite.

At \(m=l_i\), reduction is defined on all of \(R\).
For \(b=5\) the four nonzero choices of \(v\) in
\eqref{eq:test141} have discriminants \(21,29,13,37\).
They all fail. The sole remaining condition is
\(p\equiv 5^{-1}\bmod l_i\). If \(i\notin W\) all
generators of \(R^\times\), including the sign, are squares
modulo \(l_i\), contradicting this condition. If \(i\in W\)
its chosen prime gives
\[
                p=1/s,\quad Z=(s-5)/l_i,\quad
                q=p,\quad U=0 .
\]
This simultaneously solves the two quartics and the conic.
The fresh prime condition makes \(Z>0\). The assertions
on local and ordinary integer points follow from
Theorem~\ref{th:seven141} and Proposition~\ref{prop:ring141},
using \(5\not\equiv0,\pm1,\pm2,\pm4\bmod l_i\).

For the upper reduction, on input \(m,b\) run the first
\(m\) stages. Remove from \(m\) all prime factors in
\(\Sigma\), with their full powers, obtaining \(M\).
Later inverted primes are larger than \(m\). If \(M=1\)
all tests succeed. Otherwise \(R/mR=\Z/M\Z\). Compute
the subgroup of units generated by \(-1\) and the primes
already added. Future auxiliary primes are \(1\bmod M\)
by their small-modulus condition. A future output prime for index \(i\) is trivial
modulo \(M\) unless \(l_i\mid M\). Every such index is
already known because the \(l_i\) increase and exceed \(i+1\).
Ask in parallel whether the indices with \(l_i\mid M\)
that have not yet appeared belong to \(W\). A positive
answer adds a known generator, equal to \(5\) modulo
the full \(l_i\)-part of \(M\) and to \(1\) on its
complement. Indeed the stage of any future addition
exceeds \(m\). These finitely many answers give the exact
image of \(R^\times\) by finite group operations. Test
\eqref{eq:test141}, or just its \(v=0\) case for the
conic. The queries depend only on the input, and the
finite calculation terminates for every answer pattern.
This proves the truth-table upper bound.
\end{proof}

\begin{corollary}\label{cor:oddfield141}
The same coded conic \(p(l_iZ+5)=1\) gives the same
answers simultaneously in
\(\mathcal O_K[\Sigma^{-1}]\) for every number field
\(K\) of odd degree. The same is true of both quartics
over such a ring if the curve \(v^2=1-t^3\) acquires no
new affine points over \(K\).
\end{corollary}
\begin{proof}
For the conic \(p\) is a unit with \(5p\equiv1\bmod l_i\).
Taking the determinant of multiplication in an integral
basis gives
\[
        5^{[K:\Q]} N_{K/\Q}(p)\equiv1\bmod l_i .
\]
The norm belongs to \(R^\times\), so a negative input is
impossible by the nonsquare condition and odd degree.
The same witnesses as before work on positive inputs.
For the quartics the hypothesis on the affine points
recovers the five pairs. A nonsquare in \(\F_{l_i}\)
cannot become a square in the entire finite algebra
\(\mathcal O_K/l_i\mathcal O_K\) of odd dimension, by
taking determinants. Completing the square therefore
excludes the four nonzero \(v\)'s as before.
The remaining test gives the same norm obstruction.
\end{proof}

A change of the allowed prime denominators can thus alter
the decision problem even when the integral problem has
the explicit answer \eqref{eq:sevenn141}. The construction
uses the enumeration of \(W\) to fix a recursive ring once.
For a finite set of allowed primes Theorem~\ref{th:linearcase141}
gives the contrasting decision algorithm. For the coded
inputs over \(\Z\) the answer is always negative.

\section[One support for all number fields]{The same rational primes over every number field}
\label{sec:universallocal141}

The odd-degree condition in Corollary~\ref{cor:oddfield141}
came from a quadratic character. A character of increasing
order removes that restriction. To avoid any condition on
new elliptic points we change the equations, multiplying
the right-hand side by \(m^2\). In four variables we also
change the cubic in the last factor. For \(m\ge1\) put
\begin{align}
 \big(p(mZ+5)-1\big)^2&=m^2p(p^3-q^3),
                                   \label{eq:allthree141}\\
 \big(p(mZ+5)-1\big)^2&=m^2p(p^3-q^3+pU^2).
                                   \label{eq:allfour141}
\end{align}
The equations have degree four in the unknowns at every
input. The reduction uses a single prime input in both.

\begin{theorem}\label{th:universal141}
For any computably enumerable \(W\subseteq\mathbb N\)
and computable nondecreasing unbounded \(g:\mathbb N\to\mathbb N\)
there exist a recursive set \(\Sigma\) of rational primes,
with the bounds of Theorem~\ref{th:localdegree141}, and
a computable array of primes \(m_{e,j}>37\) outside \(\Sigma\).
For every number field \(K\), every \(j\ge v_2([K:\Q])\)
and every ring
\[
      \Z[\Sigma^{-1}]\subseteq A\subseteq
                        \mathcal O_K[\Sigma^{-1}],
\]
the following are equivalent at \(m=m_{e,j}\):
\begin{enumerate}
\item \(e\in W\).
\item \(p(mZ+5)=1\) is soluble over \(A\).
\item Equation \eqref{eq:allthree141} is soluble over \(A\).
\item Equation \eqref{eq:allfour141} is soluble over \(A\).
\item The \(A\)-points of \eqref{eq:allfour141} are Zariski dense.
\end{enumerate}
Both quartics are smooth, geometrically integral and use
all their variables. Each has a rational point and a point
over every \(\Z_l\), but no point over \(\Z\) at these
inputs. On an affirmative input of either quartic, after
writing \(q=p+Y\), one may take \(p\) equal to the reciprocal
of one prime in \(\Sigma\) and all other coordinates
nonnegative integers.
\end{theorem}

\begin{proof}
Over any field of characteristic zero the equation forces
\(p\ne0\). Set
\[
     t=q/p,\qquad v=\frac{p(mZ+5)-1}{mp^2},
               \qquad u=U/p
\]
with \(u=0\) in three variables. We obtain a product of
\(\mathbb G_m\) with \(v^2=1-t^3\) or with
\(v^2-u^2=1-t^3\). The former is a smooth affine cubic.
The latter is smooth by the gradient criterion, and is
geometrically integral since \((v-u)(v+u)=1-t^3\)
is primitive linear in \(v+u\). For essentiality, a
constant directional derivative annihilating the equation
must fix \(p\) by the \(Z^2\) coefficient. It must then
fix \(Z\) by the \(Z\) coefficient and \(q,U\) by the
remaining terms. With \(U=0,\ q=p\), take \(p=1/5,Z=0\)
away from five and \(p=1,Z=-4/m\) at five. This gives
the claimed rational and local points at prime \(m>37\).

Here is the ring calculation. Over an integrally closed
domain \(B\) of characteristic zero, the right-hand side
is divisible by \(p\), so \(p\) is a unit by reduction
modulo \(pB\). The element
\[
                       \frac{p(mZ+5)-1}{m}
\]
of the fraction field has square in \(B\), hence lies in
\(B\). Thus \(5p\equiv1\bmod mB\), and
\((p^{-1}-5)/m\in B\) gives a solution of the conic.
Conversely every solution of the conic lifts with
\(q=p,\ U=0\). For \(\Z\) neither unit gives the
congruence at prime \(m>37\). For a possibly nonnormal
intermediate ring we will use this necessity only after
passing to the upper ring, which is integrally closed.

Index the construction of Theorem~\ref{th:localdegree141}
by a computable bijection \(i=\langle e,j\rangle\)
from \(\mathbb N^2\) to \(\mathbb N\) with \(i\ge j\),
for example the Cantor pairing function. Use the enumerable
set of indices with \(e\in W\), and set \(m_{e,j}=l_i\).
Suppose \(e\notin W\) and write \(k=2^{i+1}\).
Every unit of \(\Z[\Sigma^{-1}]\) is a \(k\)-th power
modulo \(l_i\). For earlier primes this was required at
stage \(i+1\). The auxiliary prime \(s_i^*\) is
\(5^k\bmod l_i\). All later primes in the support and
any output prime at that stage are \(1\bmod l_i\).
The sign is a \(k\)-th power since \(2k\mid l_i-1\).
In the cyclic group \(\F_{l_i}^\times\) modulo its
\(k\)-th powers the nonsquare \(5\) has exact order \(k\).

If either quartic or the conic has a point in the upper
ring, there exists a unit \(p\) there with \(5p\equiv1\bmod l_i\).
The determinant of multiplication in an integral basis gives
\[
            5^{[K:\Q]}N_{K/\Q}(p)\equiv1\bmod l_i .
\]
Since the norm is a unit of the lower ring, this forces
\(k\mid[K:\Q]\), impossible for \(i\ge j\ge v_2([K:\Q])\).
This argument is independent of how the prime factors in
\(K\). On an affirmative input the prime \(s\) assigned to
\(i\) gives \(p=1/s,\ Z=(s-5)/m,\ Y=0,\ U=0\)
in the lower ring.

It remains to prove density in four variables. In the
product coordinates take \(p=s^{-1}s^{(m-1)a}\) for
\(a\ge0\). Each satisfies \(5p\equiv1\bmod m\).
Choose independently \(r=s^b\) with \(b\ge0\) and
\(t\in2\Z\). Set
\[
        v=\tfrac12(r+(1-t^3)/r),\qquad
        u=\tfrac12((1-t^3)/r-r).
\]
These belong to the lower ring since \(s\) is odd and
the numerators vanish modulo two. Recover
\[
         q=pt,\qquad U=pu,\qquad
         Z=(p^{-1}-5)/m+pv .
\]
These are points over the lower ring. On the open set
\(v-u\ne0\) the parameters \(p,r=v-u,t\) are independent
coordinates. The product of three infinite subsets is
Zariski dense there, proving the last assertion.
\end{proof}

\begin{example}
Suppose the degree is \(12\). Then \(v_2(12)=2\), so
\(j=2\) suffices for all fields of that degree. Even for
\(i=2\) the order required of the class of five is eight,
and \(8\nmid12\). At an affirmative input the formula
with \(a=b=0,\ t=2\) gives \(p=1/s,\ r=1,\ v=-3,\ u=-4\).
It satisfies \(v^2-u^2=-7=1-2^3\) and yields a point
with \(U=-4/s\) on the four-variable quartic.
\end{example}

\begin{corollary}\label{cor:tower141}
Let \(L/\Q\) be algebraic and suppose every finite subfield
\(K\subset L\) satisfies \(v_2([K:\Q])\le j_0\).
The same result with \(j=j_0\) holds simultaneously for
all rings between \(\Z[\Sigma^{-1}]\) and
\(\mathcal O_L[\Sigma^{-1}]\).
\end{corollary}
\begin{proof}
A finite tuple in the upper ring lies in the localisation
of the integers of a finite subfield. Apply
Theorem~\ref{th:universal141} there. The positive points
already belong to the lower ring.
\end{proof}

In particular, choosing a many-one complete enumerable set
gives undecidability for each of the indicated domains.
The support depends on the enumerable set and the sparsity
bound, and is common to all the fields. The theorem uses
a localisation even over \(\Q\). Removing the allowed
denominators makes every coded input negative. It gives
no reduction to three or four unrestricted integers.

\section[Good reduction in degree three]{Smooth cubic models at all primes}
\label{sec:goodcubic141}

At the input prime \(m\) the two quartics in
Theorem~\ref{th:universal141} reduce to \((5p-1)^2=0\).
The existence of a local integral point there says nothing
about smoothness of this reduction. A different lift of
the unit equation gives good reduction everywhere and
lowers the degree. It also gives dense affirmative fibres
in both dimensions.

For \(\delta=0,1\) use
\begin{equation}\label{eq:good141}
      p\big(5+m\big(Z(1+Y)+\delta U^2\big)\big)=1,
\end{equation}
omitting \(U\) when \(\delta=0\). Denote the resulting
schemes over \(\Z\) by \(V_{m,\delta}\). The input
parameter occurs linearly.

\begin{theorem}\label{th:good141}
Take \(\Sigma,m_{e,j},W\) as in Theorem~\ref{th:universal141}.
For either value of \(\delta\) and \(m=m_{e,j}\),
\(V_{m,\delta}\) is smooth over \(\Z\) with geometrically
integral fibres and has a \(\Z_l\)-point for every prime
\(l\). Over \(\Q\) it is rational, all variables are
essential, and it is not isomorphic even geometrically to
a product of a split one-dimensional torus with affine space.

For every number field \(K\), \(j\ge v_2([K:\Q])\) and
\(\Z[\Sigma^{-1}]\subseteq A\subseteq\mathcal O_K[\Sigma^{-1}]\),
\[
      e\in W
       \quad\Longleftrightarrow\quad V_{m,\delta}(A)\ne\varnothing
       \quad\Longleftrightarrow\quad
        V_{m,\delta}(A)\text{ is Zariski dense}.
\]
There are no ordinary integer points on these inputs.
On affirmative inputs \(p\) can be the reciprocal of a
single prime in \(\Sigma\), with all other coordinates
nonnegative integers.
\end{theorem}

\begin{proof}
Write \(G=5+m(Z(1+Y)+\delta U^2)\). Eliminating \(p\)
identifies the scheme with the principal open \(G\ne0\)
in affine space over \(\Z\), with coordinate ring obtained
by inverting \(G\). Since \(m\) is prime to five, \(G\)
is a nonzero polynomial over every residue field.
This proves smoothness and geometric integrality of the
fibres. Take \(Y=U=0\), using \(Z=0,p=1/5\) away from
five and \(Z=-4/m,p=1\) at five. These local points
have smooth reduction. Rationality also follows from
the open immersion. A constant directional derivative
killing \(pG-1\) fixes \(p\) by looking at terms
independent of \(p\). It then kills \(G\), so comparison
of the coefficients of \(Y,Z\) and, when present, \(U\)
shows that it vanishes.

Over \(\overline\Q\) the polynomial \(G\) is irreducible,
being primitive linear in \(Y\). The units in the coordinate
ring modulo constants thus form an infinite cyclic group
generated by \(G\). An isomorphism with
\(\mathbb G_m\times\mathbb A^{1+\delta}\) would send
the standard unit to a constant times \(G^{\pm1}\).
All nonzero level sets of \(G\) would then be affine
spaces. The fibre \(G=5\) has a singular point at
\(Z=0,\ Y=-1,\ U=0\), with \(U\) omitted if necessary.
This rules out such an isomorphism.

Solubility over any commutative ring with identity is
equivalent to solubility of \(p(5+mT)=1\). Read
\(T=Z(1+Y)+\delta U^2\) in one direction and use
\(Z=T,\ Y=U=0\) in the other. The norm obstruction
and the explicit solution from Theorem~\ref{th:universal141}
give the equivalence with \(e\in W\) and the assertions
about coordinates.

Finally take an assigned prime \(s\) for an affirmative
input. In the lower ring let
\[
 p=s^{-1}s^{(m-1)a},\qquad r=s^b,\qquad
 Y=r-1,\qquad Z=\frac{(p^{-1}-5)/m-\delta U^2}{r},
 \qquad a,b\in\mathbb N .
\]
When present let \(U\) range independently over the integers.
These coordinates belong to the ring by Fermat's little
theorem. In the open set \(1+Y\ne0\) the coordinates
\(p,r\) and, when present, \(U\), parametrise a product of
two tori with a possible affine line. The displayed choices
form a product of infinite sets. They are Zariski dense.
\end{proof}

\begin{example}
The numerical values \(m=41,\ s=251=5+6m\) illustrate the
unit congruence independently of the prime selection.
The point \(p=1/251,\ Z=6,\ Y=0\), with \(U=0\) if present,
satisfies \eqref{eq:good141} over \(\Z[1/251]\).
The same equation has no point over \(\Z\), since
\(5\not\equiv\pm1\bmod41\).
\end{example}

The cubic result has a simple source of undecidability.
The arithmetic is already present in the two-variable
unit equation. The cubic models add good reduction and
density with all coordinates essential. They admit a
polynomial section over that equation, as the substitutions
in the proof show. They have no positive-genus quotient
of the kind used in the elliptic construction.

\subsection{The least extension degree}

The auxiliary prime at each stage makes the necessary degree
condition exact. We measure the degree of a field in which
a point exists, allowing the field to vary.

\begin{theorem}\label{th:mindegree141}
Use the support and the Cantor pairing of
Theorem~\ref{th:universal141}. Fix \(e,j\), write
\(i=\langle e,j\rangle,\ m=m_{e,j},\ k=2^{i+1}\).
For each of the conic, the two quartics
\eqref{eq:allthree141}--\eqref{eq:allfour141} and the two
cubics \eqref{eq:good141}, the set of degrees \([K:\Q]\)
of number fields in which the equation has a point over
\(\mathcal O_K[\Sigma^{-1}]\) is
\[
         \begin{cases}
         \mathbb Z_{>0}& e\in W,\\
         k\mathbb Z_{>0}& e\notin W .
         \end{cases}
\]
The same sets result if only totally real fields are
allowed. For an excluded input the degree-\(k\) field
can be chosen totally real, with the solution requiring
no prime denominator besides \(s_i^*\).
\end{theorem}
\begin{proof}
Over the indicated integrally closed rings all five tests
are equivalent to the conic. For \(e\in W\) the rational
witness works in every field. If \(e\notin W\), the norm
calculation in Theorem~\ref{th:universal141} shows that
\(k\mid [K:\Q]\), without assuming any bound on that
degree.

Let \(s=s_i^*\) and \(d=(5^k-s)/m^k\in\Z\).
For a positive integer \(N\) put
\[
       f_N(X)=X^k-d+N(5+mX)\prod_{a=1}^{k-2}(X-a).
\]
This is monic of degree \(k\), also for \(k=2\) with empty
product. It satisfies \(m^k f_N(-5/m)=s\), since \(k\)
is even. For any root \(z\), \(5+mz\) divides \(s\) in
\(\Z[z]\). Indeed the difference
\(m^k(f_N(-5/m)-f_N(z))\) is an integral polynomial
multiple of \(5+mz\). Thus
\[
             Z=z,\qquad p=(5+mz)^{-1}\in\Z[z,1/s]
\]
solves the conic. The lower bound just proved forces
\([\Q(z):\Q]=k\), so the polynomial is irreducible.

For large \(N\), \(f_N/N\) has a real root in each of
\(k-1\) disjoint intervals around the simple real roots
of \((5+mX)\prod_{a=1}^{k-2}(X-a)\), by signs at their
endpoints. The remaining root is real by conjugation.
One can find such \(N\) by increasing it and counting
real roots. This gives the totally real field of minimal
degree.

Finally every totally real field \(K_0\) has a totally
real extension of any prescribed positive relative degree
\(h\). For \(h>1\) choose a rational prime \(r\) unramified
in \(K_0\) and use
\[
                  \prod_{a=1}^h (X-arM)+r .
\]
It is Eisenstein at a prime above \(r\). Scaling \(X\)
by \(rM\) shows, by the same sign argument, that all roots
are real for large \(M\). This proves sufficiency at every
multiple, and also supplies all the degrees in the
affirmative case by starting at \(\Q\).
\end{proof}

\begin{example}
At \(i=0\), the negative case has \(k=2\). Write
\(d=(25-s_0^*)/m^2\). The polynomial is
\(X^2+NmX+5N-d\), with discriminant \(N^2m^2-20N+4d\).
This is positive for large \(N\), and the product of the
two conjugates of \(5+mZ\) is \(25-m^2d=s_0^*\).
Thus an auxiliary prime which is a square modulo the input
can give a quadratic solution even though it cannot supply
a rational one.
\end{example}

The spectrum quantifies over fields of a given degree.
It does not assert solubility in each field of an allowed
degree. The construction places the computational difficulty
in the choice of a fixed recursive localisation.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.

\begingroup\small
\begin{thebibliography}{99}
\bibitem{DPR} M. Davis, H. Putnam and J. Robinson.
\href{https://doi.org/10.2307/1970289}{The decision problem for exponential Diophantine equations}.
\emph{Ann. of Math.} (2) \textbf{74} (1961), 425--436.
\bibitem{Mat} Yu. V. Matiyasevich.
\href{https://doi.org/10.1070/IM1971v005n01ABEH001004}{Diophantine representation of enumerable predicates}.
\emph{Math. USSR-Izv.} \textbf{5} (1971), 1--28.
\bibitem{SX} Z.-W. Sun and J. Xie.
\href{https://hexagonmath.org/pdf/2612.00568v1}{On Hilbert's tenth problem with 4 or 5 unknowns}.
Hexagon preprint 2612.00568v1, 6 December 2026.
\bibitem{AEC} J. H. Silverman.
\href{https://doi.org/10.1007/978-0-387-09494-6}{The Arithmetic of Elliptic Curves}.
Second edition, Springer, 2009.
\bibitem{BEG} A. B\'erczes, J.-H. Evertse and K. Gy\H{o}ry.
\href{https://doi.org/10.5486/PMD.2013.5748}{Effective results for hyper- and superelliptic equations over number fields}.
\emph{Publ. Math. Debrecen} \textbf{82} (2013), 727--756, Theorems 2.1 and 2.2.
\bibitem{LO126} J. C. Lagarias and A. M. Odlyzko.
Effective versions of the Chebotarev density theorem.
In A. Fr\"ohlich (ed.), \emph{Algebraic Number Fields},
Academic Press, London, 1977, 409--464.
\bibitem{Cat141} P. Mih\u ailescu.
\href{https://doi.org/10.1515/crll.2004.048}{Primary cyclotomic
units and a proof of Catalan's conjecture}.
\emph{J. Reine Angew. Math.} \textbf{572} (2004), 167--195.
\bibitem{Poonen03} B. Poonen.
\href{https://arxiv.org/abs/math/0306277}{Hilbert's Tenth Problem and
Mazur's conjecture for large subrings of \(\Q\)}.
\emph{J. Amer. Math. Soc.} \textbf{16} (2003), 981--990.
\bibitem{PS35} B. Poonen and A. Shlapentokh.
\href{https://math.mit.edu/~poonen/papers/bigsubrings.pdf}{Diophantine definability of infinite discrete nonarchimedean sets and Diophantine models over large subrings of number fields}.
\emph{J. Reine Angew. Math.} \textbf{588} (2005), 27--47.
\end{thebibliography}
\endgroup
\end{document}